\documentclass[11pt,letterpaper]{article}

\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{inputtheorem}[theorem]{Input theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}

\newcommand{\cA}{\mathcal A}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\title{Functional Erd\H{o}s--Tur\'an and Total-Cycle Laws for\\
Comparable-Rate Luce Permutations}
\author{Christopher D. Long}
\date{Revised 1 December 2026}

\hypersetup{allcolors=blue!50!black}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Functional Erd\H{o}s--Tur\'an and Total-Cycle Laws for Comparable-Rate Luce Permutations}}
\begin{document}
\maketitle

\begin{abstract}
Let $\sigma_n$ be the Luce permutation induced by independent exponential
clocks whose rates, after a common rescaling, lie in $[1,\kappa]$ for one
fixed $\kappa<\infty$.  This manuscript strengthens the scalar
Erd\H{o}s--Tur\'an theorem to a process-level universality statement.  If
$C_{n,r}$ is the number of $r$-cycles, set
\[
 K_n(t)=\sum_{r\le n^t}C_{n,r},
 \qquad
 \cO_n(t)=\log\lcm\{r\le n^t:C_{n,r}>0\},
 \qquad 0\le t\le1.
\]
We prove, using the switching inputs explicitly stated below and proved in
the companion switching paper, that
\[
 \left(
 \frac{K_n(t)-t\log n}{\sqrt{\log n}},
 \frac{\cO_n(t)-\frac12t^2(\log n)^2}
      {\sqrt{\frac13(\log n)^3}}
 \right)_{0\le t\le1}
 \Rightarrow
 \left(
 W(t),\sqrt3\int_0^t u\,\dd W(u)
 \right)_{0\le t\le1}
\]
in $D([0,1],\R^2)$.  The main new intermediate statement is a
high-dimensional product-Poisson approximation: throughout the growing
window
\[
 (\log n)^3<r\le \frac{n}{(\log n)^{A_0}},
\]
the entire cycle-count vector is asymptotically independent with coordinates
$\Pois(1/r)$ in total variation.  It follows from an approximate Campbell
identity obtained directly from the marked one-switch formula and a
configuration-space Poisson Stein argument.  The existing three-clock and
von Mangoldt estimates then transfer the additive process to the truncated
least-common-multiple process uniformly in time.  We also derive an
isonormal Gaussian limit for bounded logarithmic-scale cycle weights and the
joint endpoint law
\[
 \left(
 \frac{K_n-\log n}{\sqrt{\log n}},
 \frac{\log\ord(\sigma_n)-\frac12(\log n)^2}
      {\sqrt{\frac13(\log n)^3}}
 \right)
 \Rightarrow
 N\!\left(0,
 \begin{pmatrix}1&\sqrt3/2\\ \sqrt3/2&1\end{pmatrix}\right).
\]
The process limit also holds with pointwise exact-mean centering and,
conditionally in probability, for independent random rate environments
whose maximum-to-minimum ratios are tight. The centered and normalized
empirical distribution process of logarithmic cycle lengths converges to
a Brownian bridge. The final section
records how this qualitative process proof interfaces with,
but does not replace, the frequency-sensitive Berry--Esseen branch.
\end{abstract}

\tableofcontents

\section{Introduction and theorem map}

For a permutation $\pi\in S_n$,
\[
 \ord(\pi)=\lcm\{\text{cycle lengths of }\pi\}.
\]
For a uniform permutation, Erd\H{o}s and Tur\'an proved that
$\log\ord(\pi)$ is asymptotically Gaussian after centering by
$\frac12(\log n)^2$ and scaling by $\sqrt{\frac13(\log n)^3}$
\cite{ErdosTuran1967}.  The scalar comparable-rate Luce theorem proves that
this normalization survives arbitrary bounded triangular arrays of clock
rates; see \cite{LongOrder2026}.  The purpose of this manuscript is to
identify the full logarithmic-scale Gaussian field behind that endpoint
law.

For uniform permutations, DeLaurentis and Pittel already proved the
Brownian limit for the logarithmic cycle-count process, its empirical
Brownian-bridge consequence, and a functional route to the
Erd\H{o}s--Tur\'an law~\cite{DeLaurentisPittel1985}.
Poisson approximation of permutation cycles is classical; see
\cite{ABT2003,BarbourTavare1994}. The contribution here is the extension to
arbitrary comparable Luce rate arrays through a marked switching argument,
with total-variation control of an entire growing intermediate vector and
a joint count/least-common-multiple process limit.

Chatterjee, Diaconis, and Kim ask about cycle statistics and the order of
Luce permutations~\cite{CDK2024}. The present theorem gives a joint
functional answer in the comparable-rate class. It does not settle their
questions for arbitrary positive arrays or the unbounded-ratio Sukhatme
regime. The rank permutation used below is the inverse of the exponential
sampling list; inversion preserves every cycle length and the order.

Throughout, $W$ denotes a standard Brownian motion.  Define
\begin{equation}\label{eq:processes-intro}
 K_n(t)=\sum_{r\le n^t}C_{n,r},
 \qquad
 B_n(t)=\sum_{r\le n^t}(\log r)C_{n,r},
\end{equation}
and
\begin{equation}\label{eq:order-process-intro}
 \cO_n(t)=\log\lcm\{r\le n^t:C_{n,r}>0\}.
\end{equation}
The convention is that the least common multiple of the empty set is one.

\begin{theorem}[Bivariate functional Erd\H{o}s--Tur\'an theorem]
\label{thm:main-functional}
Let $\sigma_n$ be a Luce permutation whose positive rates satisfy
\[
 \sup_n\frac{\max_i\theta_{n,i}}{\min_i\theta_{n,i}}<\infty.
\]
Then, in $D([0,1],\R^2)$ with the $J_1$ topology,
\begin{equation}\label{eq:main-functional}
 \boxed{
 \left(
 \frac{K_n(t)-t\log n}{\sqrt{\log n}},
 \frac{\cO_n(t)-\frac12t^2(\log n)^2}
      {\sqrt{\frac13(\log n)^3}}
 \right)_{0\le t\le1}
 \Rightarrow
 \left(
 W(t),\sqrt3\int_0^t u\,\dd W(u)
 \right)_{0\le t\le1}.}
\end{equation}
The convergence is uniform over all triangular arrays satisfying a fixed
comparability bound.
\end{theorem}

The limiting covariance kernels are
\begin{align}
 \Cov(W(s),W(t))&=s\wedge t,\label{eq:cov-count-count}\\
 \Cov\left(W(s),\sqrt3\int_0^t u\,\dd W(u)\right)
 &=\frac{\sqrt3}{2}(s\wedge t)^2,\label{eq:cov-count-order}\\
 \Cov\left(\sqrt3\int_0^s u\,\dd W(u),
            \sqrt3\int_0^t u\,\dd W(u)\right)
 &=(s\wedge t)^3.\label{eq:cov-order-order}
\end{align}
In particular, the second coordinate alone has the same law as
$B(t^3)$ for another standard Brownian motion $B$.

\begin{corollary}[Joint endpoint law]
\label{cor:endpoint-joint}
Writing $K_n=K_n(1)$,
\begin{equation}\label{eq:endpoint-joint}
 \boxed{
 \left(
 \frac{K_n-\log n}{\sqrt{\log n}},
 \frac{\log\ord(\sigma_n)-\frac12(\log n)^2}
      {\sqrt{\frac13(\log n)^3}}
 \right)
 \Rightarrow
 N\!\left(0,
 \begin{pmatrix}
 1&\sqrt3/2\\[1mm]
 \sqrt3/2&1
 \end{pmatrix}\right).}
\end{equation}
\end{corollary}

\begin{corollary}[Total-cycle CLT and expectation centering]
\label{cor:total-cycle-clt}
Under the hypothesis of Theorem~\ref{thm:main-functional},
\[
 \Ee K_n=\log n+O_\kappa(\log\log n),
\]
and both
\[
 \frac{K_n-\log n}{\sqrt{\log n}}\Rightarrow N(0,1),
 \qquad
 \frac{K_n-\Ee K_n}{\sqrt{\log n}}\Rightarrow N(0,1).
\]
The expectation conclusion is established directly from the mean switching
identity, not inferred from total variation for an unbounded statistic.
\end{corollary}

The process theorem follows from a stronger intermediate-window statement.

\begin{theorem}[Product-Poisson approximation of the intermediate cycle field]
\label{thm:TV-main}
After the normalization $1\le\theta_{n,i}\le\kappa$, choose the cutoffs
$b_n,U_n$ in \eqref{eq:cutoffs}.  Let
\[
 \xi_n=(C_{n,r})_{b_n<r\le U_n}.
\]
Let $(Z_{n,r})_{b_n<r\le U_n}$ be independent with
\[
 Z_{n,r}\sim\Pois(1/r).
\]
Then
\begin{equation}\label{eq:TV-main}
 \boxed{
 d_{\TV}\left(
 \cL(\xi_n),
 \bigotimes_{b_n<r\le U_n}\Pois(1/r)
 \right)\longrightarrow0.}
\end{equation}
The convergence is uniform over all rate arrays in $[1,\kappa]$.
\end{theorem}

This theorem is stronger than what is required for a scalar characteristic
function.  It says that the entire growing cycle vector in the range that
carries the Erd\H{o}s--Tur\'an variance is asymptotically the classical
independent Poisson field.

There is also a convenient Gaussian-random-measure formulation.  Put
$\ell_n=\log n$ and $u_{n,r}=\log r/\ell_n$.

\begin{theorem}[Logarithmic-scale Gaussian cycle field]
\label{thm:isonormal}
For every fixed collection of bounded Riemann-integrable functions
$f_1,\ldots,f_d:[0,1]\to\R$, define
\begin{equation}\label{eq:Gn-f}
 \mathbb G_n(f)
 =\frac1{\sqrt{\ell_n}}
 \left[
 \sum_{r=1}^n f(u_{n,r})C_{n,r}
 -\sum_{r=1}^n\frac{f(u_{n,r})}{r}
 \right].
\end{equation}
Then
\begin{equation}\label{eq:isonormal}
 \bigl(\mathbb G_n(f_1),\ldots,\mathbb G_n(f_d)\bigr)
 \Rightarrow N(0,\Sigma),
 \qquad
 \Sigma_{ij}=\int_0^1f_i(u)f_j(u)\,\dd u.
\end{equation}
Equivalently,
\[
 \mathbb G_n(f)\Rightarrow\int_0^1 f(u)\,\dd W(u)
\]
in every fixed finite family of test functions.
\end{theorem}

The indicator weights $f(u)=\one_{[0,t]}(u)$ give the cycle-count process.
The weights $f(u)=\sqrt3u\one_{[0,t]}(u)$ give the normalized additive order
process.  The least-common-multiple process then follows from a uniform
additive-to-LCM transfer.

\subsection*{Proof architecture}

The argument has five modules.

\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=2.4em]
\item The quantitative endpoint theory from the scalar paper gives a
one-block bound for
\[
 \Delta_{n,r}=\Ee\left|S_{n,r}/n-1\right|.
\]
Repeating its dyadic summation without the logarithmic weight yields
\[
 \sum_j\sup_{2^jb_n\le r<2^{j+1}b_n}\Delta_{n,r}=o(1).
\]

\item The marked one-switch identity is tested against arbitrary bounded
functions of the complete intermediate cycle vector.  Away from the short
source-cycle exception, the switch adds exactly one $r$-cycle and changes no
other intermediate coordinate.  This gives an approximate Campbell identity.

\item An immigration--death Stein equation converts the Campbell identity
into total-variation approximation by a product of Poisson variables.  The
Stein constant is dimension-free.

\item The product-Poisson field satisfies a standard triangular-array
martingale functional CLT on the logarithmic coordinate
$u=\log r/\log n$.  Total variation transfers this process theorem to the
Luce cycle vector.  Crude cycle bounds restore the omitted short and long
ranges.

\item The discrepancy $B_n(t)-\cO_n(t)$ is nonnegative and nondecreasing in
$t$.  Hence its path supremum equals its endpoint value.  The existing
three-clock/von Mangoldt estimate
\[
 \Ee[B_n(1)-\cO_n(1)]=O_\kappa(\log n\log\log n)
\]
therefore transfers the whole additive process to the LCM process.
\end{enumerate}

\subsection*{Dependency and review boundary}

The scoped functional audit of 11 October 2026 was followed by a complete
internal proof and reference review on 1 December. This revision makes
the uniform exact-mean consequence explicit, extends the process theorem
to independent random environments with tight rate ratios, and records
the empirical bridge corollary with its classical attribution. The scalar
characteristic-function proof remains a separate manuscript. This
AI-assisted review is not independent refereeing or formal verification.

The total-cycle theorem uses no macroscopic Poisson--Dirichlet input and
no historical total-cycle candidate. The input statements below specify
the precise mathematical dependency boundary. The quantitative
truncation-uniform estimates are recorded explicitly in the revised
switching paper as Corollary~\texttt{cor:quantitative-truncation-interface}.

\section{Model and imported switching inputs}

After a common rescaling, assume throughout that
\begin{equation}\label{eq:comparable}
 1\le\theta_{n,i}\le\kappa,
 \qquad 1\le i\le n,
\end{equation}
for one fixed $\kappa<\infty$.  Let
\[
 X_{n,i}\sim\Exp(\theta_{n,i}),
 \qquad 1\le i\le n,
\]
be independent, as in the exponential-race representation of the Luce
model~\cite{Luce1959}, and let $\sigma_n(i)$ be the rank of $X_{n,i}$ among the
$n$ clocks.  Write $C_{n,r}$ for the number of $r$-cycles and $L_n(i)$ for
the cycle length containing $i$.

For distinct $i,j$, put
\begin{equation}\label{eq:Rij}
 R_{ij}=\exp\{-(\theta_{n,i}-\theta_{n,j})(X_{n,j}-X_{n,i})\},
 \qquad R_{ii}=1,
\end{equation}
and define
\begin{equation}\label{eq:S-n-r}
 S_{n,r}=\sum_{i:L_n(i)>r}R_{i,\sigma_n^r(i)}.
\end{equation}

\begin{inputtheorem}[Marked one-switch identity, moments, and tails]
\label{input:one-switch}
For every $1\le r<n$ and every bounded complex function
$\Phi:S_n\to\mathbb C$,
\begin{equation}\label{eq:marked-switch}
 r(n-r)\Ee[C_{n,r}\Phi(\sigma_n)]
 =\Ee\sum_{i:L_n(i)>r}
 R_{i,\sigma_n^r(i)}
 \Phi\bigl(\sigma_n\circ(i\,\sigma_n^r(i))\bigr).
\end{equation}
In particular,
\begin{equation}\label{eq:mean-switch}
 r(n-r)\Ee C_{n,r}=\Ee S_{n,r}.
\end{equation}
Put
\[
 \lambda_\kappa=
 \begin{cases}
 \infty,&\kappa=1,\\[1mm]
 \kappa/(\kappa-1),&\kappa>1.
 \end{cases}
\]
For every $1<p<\lambda_\kappa$,
\begin{equation}\label{eq:selected-p}
 \sup_{n,r}\frac1n\Ee\sum_{i:L_n(i)>r}
 R_{i,\sigma_n^r(i)}^p<\infty.
\end{equation}
Moreover, the truncation and fresh-pair tail estimates stated in the scalar
paper hold uniformly, and $\Ee R_{ij}=1$ for every $i,j$.
\end{inputtheorem}

This is the exact input used in the current scalar draft
\cite{LongOrder2026}.  It implies the following crude bounds.

\begin{lemma}[Crude cycle, root, and tail bounds]
\label{lem:crude}
Uniformly in $1\le r<n$,
\begin{equation}\label{eq:Cr-crude}
 \Ee C_{n,r}\le \frac{C_\kappa n}{r(n-r)}.
\end{equation}
If $I_n$ is uniform on $[n]$, independently of the clocks, then for
$a\le n/2$,
\begin{equation}\label{eq:root-crude}
 \Pp\{L_n(I_n)\le a\}\le C_\kappa a/n.
\end{equation}
Consequently, for $b\le n/2$ and $U\le n/2$,
\begin{align}
 \Ee\sum_{r\le b}C_{n,r}&=O_\kappa(\log(eb)),
 \label{eq:small-count-tail}\\
 \Ee\sum_{r>U}C_{n,r}&=O_\kappa(1+\log(n/U)),
 \label{eq:large-count-tail}\\
 \Ee\sum_{r\le b}(\log r)C_{n,r}
 &=O_\kappa((\log(eb))^2),
 \label{eq:small-weight-tail}\\
 \Ee\sum_{r>U}(\log r)C_{n,r}
 &\le C_\kappa\log n\{1+\log(n/U)\}.
 \label{eq:large-weight-tail}
\end{align}
\end{lemma}

\begin{proof}
Equation~\eqref{eq:Cr-crude} follows from
\eqref{eq:mean-switch} and $\Ee S_{n,r}\le C_\kappa n$.  Since
\[
 \Pp\{L_n(I_n)=r\}=\frac{r\Ee C_{n,r}}n,
\]
summing over $r\le a$ proves \eqref{eq:root-crude}.  For $r\le n/2$,
\eqref{eq:Cr-crude} gives $\Ee C_{n,r}\le C_\kappa/r$.  Harmonic summation
proves the first and third estimates and the portions of the second and
fourth estimates below $n/2$.  There is deterministically at most one cycle
longer than $n/2$.
\end{proof}

Fix $p=2$ if $\kappa=1$ and $p=1+1/(2(\kappa-1))$ otherwise. Then
\begin{equation}\label{eq:p-beta}
 1<p<\lambda_\kappa,
 \qquad
 \beta=1-\frac1p>0,
\end{equation}
and $p,\beta$ depend only on $\kappa$.
The process argument needs a slightly stronger upper cutoff than the scalar
CLT.  To align this branch with the Berry--Esseen supplement, choose
\begin{equation}\label{eq:A0-choice}
 A_0>\max\left\{32\kappa^2,\frac4\beta,4\right\},
\end{equation}
and put
\begin{equation}\label{eq:cutoffs}
 b_n=\left\lceil(\log n)^3\right\rceil,
 \qquad
 U_n=\left\lfloor\frac{n}{(\log n)^{A_0}}\right\rfloor.
\end{equation}
For all sufficiently large $n$,
\begin{equation}\label{eq:cutoff-range}
 2U_n\le n/2.
\end{equation}

Put
\begin{equation}\label{eq:Delta}
 \Delta_{n,r}=\Ee\left|\frac{S_{n,r}}n-1\right|.
\end{equation}
For a dyadic lower endpoint $a$, set
\begin{equation}\label{eq:block-parameters}
 \delta=\frac{4a}{n},
 \qquad
 L_a=\log\frac1\delta,
 \qquad
 m=\left\lfloor\min\left\{\frac a3,\sqrt{L_a}\right\}\right\rfloor.
\end{equation}

\begin{inputtheorem}[Quantitative one-block switching]
\label{input:block}
There is $C_\kappa<\infty$ such that, uniformly for
$b_n\le a\le U_n$ and $a\le r<2a$,
\begin{equation}\label{eq:block-delta}
 \Delta_{n,r}
 \le C_\kappa(\Gamma_{n,a}+n^{-1})^{\eta},
 \qquad
 \eta=\frac1{2\kappa},
\end{equation}
where
\begin{align}
 \Gamma_{n,a}\le C\bigg[&
 (1-\alpha_0)^{m-1}
 +m\delta^{1/4}
 +\frac{m^2}{n\delta^{1/2}}
 +m\delta^{1/(4\kappa)}
 +\frac{m\log n}{n\delta^{1/2}}
 \notag\\
 &+\delta^{1/(4\kappa)}
 +\delta^{1/2}L_a
 +\delta
 +g_{n,a}\bigg],
 \label{eq:Gamma}
\end{align}
with
\begin{equation}\label{eq:g-na}
 g_{n,a}\le C\left[
 \delta^{-1/4}L_a e^{-cn\delta^{1/2}}
 +n^2\delta^{-1/4}e^{-cn\delta^{3/4}}
 +n^{-2}
 \right].
\end{equation}
All constants depend only on $\kappa$.
\end{inputtheorem}

This theorem is the quantitative finite-endpoint interface proved and used in
the current scalar paper.  We also import the arithmetic output of its
three-clock section.

\begin{inputtheorem}[Two-cycle domination and endpoint product--LCM bound]
\label{input:arithmetic}
Whenever $r+s\le n/2$,
\begin{equation}\label{eq:pair-input}
 \Ee\left[C_{n,r}(C_{n,s}-\one_{\{r=s\}})\right]
 \le\frac{C_\kappa}{rs}.
\end{equation}
Moreover, with
\[
 B_n=B_n(1)=\sum_{r=1}^n(\log r)C_{n,r},
 \qquad O_n=\ord(\sigma_n),
\]
one has
\begin{equation}\label{eq:product-lcm-input}
 \Ee[B_n-\log O_n]
 \le C_\kappa\log n\log\log n.
\end{equation}
\end{inputtheorem}

The pair estimate follows from the exact rate-oriented three-clock identity;
the endpoint discrepancy follows by the von Mangoldt overlap decomposition.
Both are proved in \cite{LongOrder2026}.

\section{Unweighted dyadic summability}

The scalar proof sums $\Delta_{n,r}$ with a logarithmic block weight.  The
Campbell identity needs the stronger unweighted sum to tend to zero.

Let
\begin{equation}\label{eq:dyadic-aj}
 a_j=2^jb_n,
\end{equation}
and sum over those $j$ for which $a_j\le U_n$.

\begin{proposition}[Unweighted dyadic switching summability]
\label{prop:unweighted}
One has
\begin{equation}\label{eq:unweighted}
 \boxed{
 \sum_{j:a_j\le U_n}
 \sup_{a_j\le r<2a_j}\Delta_{n,r}
 \longrightarrow0.}
\end{equation}
The convergence is uniform over all rate arrays in $[1,\kappa]$.
\end{proposition}

\begin{proof}
Write
\[
 \delta_j=\frac{4a_j}{n},
 \qquad
 L_j=\log\frac1{\delta_j}.
\]
Since $a_j\ge b_n=(\log n)^3$ and $L_j\le\log n$, the minimum in
\eqref{eq:block-parameters} is attained by $\sqrt{L_j}$ for all large $n$,
uniformly in $j$.  Thus $m_j\asymp\sqrt{L_j}$.  Also
\begin{equation}\label{eq:Lj-min}
 L_j\ge A_0\log\log n-O(1).
\end{equation}
Because $0<\eta\le1$, the map $x\mapsto x^\eta$ is subadditive.  We may
therefore sum the contributions of the terms in \eqref{eq:Gamma}
separately.

For the reset term,
\begin{align*}
 \sum_j(1-\alpha_0)^{\eta(m_j-1)}
 &\le C\sum_{L_j\ge A_0\log\log n-O(1)}e^{-c\sqrt{L_j}}\\
 &\le C(1+\sqrt{\log\log n})
 e^{-c'\sqrt{\log\log n}}
 \longrightarrow0.
\end{align*}
Here the $L_j$ lie on an arithmetic lattice with fixed spacing.

After taking the $\eta$-power, every term involving a positive power of
$\delta_j$ is bounded by
\[
 C L_j^d e^{-\gamma L_j}
\]
for fixed $d\ge0$ and $\gamma>0$.  The smallest exponent comes from
$m\delta^{1/(4\kappa)}$ and is at least $1/(8\kappa^2)$.  Hence
\begin{equation}\label{eq:delta-sum}
 \sum_j L_j^d e^{-\gamma L_j}
 \le C(\log\log n)^d(\log n)^{-\gamma A_0}
 \longrightarrow0.
\end{equation}

For the terms containing $(n\delta_j^{1/2})^{-1}$, use
$m_j\le\sqrt{\log n}$ and $a_j\ge(\log n)^3$ to obtain
\[
 \frac{m_j^2+m_j\log n}{n\delta_j^{1/2}}
 \le C\frac{(\log n)^{3/2}}{\sqrt{na_j}}
 \le \frac{C}{\sqrt n}.
\]
After taking the $\eta$-power and summing over $O(\log n)$ blocks, the
contribution is $O((\log n)n^{-\eta/2})=o(1)$.

The first two terms in \eqref{eq:g-na} are superpolynomially small uniformly
for $a_j\ge(\log n)^3$.  The $n^{-2}$ term and the additional $n^{-1}$ in
\eqref{eq:block-delta} contribute $O((\log n)n^{-\eta})=o(1)$.  Combining
the estimates proves \eqref{eq:unweighted}.
\end{proof}

\begin{remark}[A usable explicit error]
\label{rem:explicit-unweighted}
The proof gives a deterministic $\varepsilon_n^{\mathrm{sw}}\downarrow0$,
depending only on $\kappa$, such that
\[
 \sum_j\sup_{a_j\le r<2a_j}\Delta_{n,r}
 \le\varepsilon_n^{\mathrm{sw}}.
\]
One may take a sum of terms of the schematic form
\[
 (1+\sqrt{\log\log n})e^{-c_\kappa\sqrt{\log\log n}},
 \quad
 (\log\log n)^d(\log n)^{-A_0/(8\kappa^2)},
 \quad
 (\log n)n^{-1/(4\kappa)}.
\]
No optimization is needed for the qualitative process theorem.
\end{remark}

\section{An approximate Campbell identity}

Let
\begin{equation}\label{eq:I-n}
 \cI_n=\{r\in\Z:b_n<r\le U_n\},
 \qquad
 \xi_n=(C_{n,r})_{r\in\cI_n}\in\Z_+^{\cI_n}.
\end{equation}
For $r\in\cI_n$, let $e_r$ denote the corresponding unit vector and put
\begin{equation}\label{eq:a-n-r}
 a_{n,r}=\frac{n}{r(n-r)}=\frac1r+\frac1{n-r}.
\end{equation}

The switch in \eqref{eq:marked-switch} cuts a single source cycle at two
marked points.

\begin{lemma}[Exact intermediate-vector effect of a good split]
\label{lem:good-split}
Fix $r\in\cI_n$ and a source label $i$ with
\[
 L_n(i)>r+U_n.
\]
Then
\begin{equation}\label{eq:good-split-vector}
 \xi_n\bigl(\sigma_n\circ(i\,\sigma_n^r(i))\bigr)
 =\xi_n(\sigma_n)+e_r.
\end{equation}
\end{lemma}

\begin{proof}
The transposition cuts the source cycle of length $L=L_n(i)$ into cycles of
lengths $r$ and $L-r$.  The source length satisfies $L>U_n$, and the residual
length satisfies $L-r>U_n$.  Thus the source and residual lengths are both
outside $\cI_n$, while the new $r$-cycle lies in $\cI_n$.  All other cycles
are unchanged.
\end{proof}

The exceptional source-cycle probability is uniformly summable.

\begin{lemma}[Exceptional source-cycle estimate]
\label{lem:exceptional}
Uniformly for $r\in\cI_n$,
\begin{equation}\label{eq:exceptional}
 \frac1n\Ee\sum_{i:L_n(i)>r}
 R_{i,\sigma_n^r(i)}
 \one_{\{L_n(i)\le r+U_n\}}
 \le C_\kappa\left(\frac{U_n}{n}\right)^\beta.
\end{equation}
\end{lemma}

\begin{proof}
Let $I_n$ be uniform on $[n]$, independently of the clocks.  The left side
is
\[
 \Ee\left[
 R_{I_n,\sigma_n^r(I_n)}
 \one_{\{r<L_n(I_n)\le r+U_n\}}
 \right].
\]
Apply H\"older's inequality with exponents $p$ and $p/(p-1)$.  The selected
$p$th moment is uniformly bounded by \eqref{eq:selected-p}.  Since
$r+U_n\le2U_n\le n/2$, \eqref{eq:root-crude} gives
\[
 \Pp\{L_n(I_n)\le r+U_n\}
 \le C_\kappa U_n/n.
\]
The conjugate H\"older exponent contributes the power
$\beta=1-1/p$.
\end{proof}

\begin{proposition}[Approximate Campbell identity]
\label{prop:Campbell}
For every family of functions
\[
 g_r:\Z_+^{\cI_n}\to[-1,1],
 \qquad r\in\cI_n,
\]
one has
\begin{align}
 &\left|
 \Ee\sum_{r\in\cI_n}C_{n,r}g_r(\xi_n-e_r)
 -\sum_{r\in\cI_n}a_{n,r}\Ee g_r(\xi_n)
 \right|
 \le\varepsilon_n,
 \label{eq:Campbell}
\end{align}
where
\begin{equation}\label{eq:epsilon-n}
 \varepsilon_n
 \le C_\kappa\varepsilon_n^{\mathrm{sw}}
 +C_\kappa(\log n)\left(\frac{U_n}{n}\right)^\beta
 \longrightarrow0.
\end{equation}
Here $g_r(\xi_n-e_r)$ is assigned any value when $C_{n,r}=0$, since it is
multiplied by $C_{n,r}$.
\end{proposition}

\begin{proof}
Fix $r\in\cI_n$.  Define a bounded function on permutations by
\[
 \Phi_r(\pi)=
 \begin{cases}
 g_r(\xi(\pi)-e_r),&C_r(\pi)\ge1,\\
 0,&C_r(\pi)=0,
 \end{cases}
\]
where $\xi(\pi)$ is the intermediate cycle vector of $\pi$.  Apply
\eqref{eq:marked-switch}.  Every switch on the right creates an $r$-cycle,
so the first case in the definition of $\Phi_r$ applies there.  On
$\{L_n(i)>r+U_n\}$, Lemma~\ref{lem:good-split} gives
\[
 \Phi_r\bigl(\sigma_n\circ(i\,\sigma_n^r(i))\bigr)
 =g_r(\xi_n).
\]
On the complementary source-cycle range, the difference between this
quantity and $g_r(\xi_n)$ is at most two.  Dividing the marked identity by
$r(n-r)$ therefore gives
\begin{align}
 &\left|
 \Ee[C_{n,r}g_r(\xi_n-e_r)]
 -a_{n,r}\Ee g_r(\xi_n)
 \right|
 \notag\\
 &\qquad\le
 a_{n,r}\Delta_{n,r}
 +2a_{n,r}
 \frac1n\Ee\sum_{i:L_n(i)>r}
 R_{i,\sigma_n^r(i)}
 \one_{\{L_n(i)\le r+U_n\}}.
 \label{eq:Campbell-one-r}
\end{align}

Since $r\le U_n\le n/2$, $a_{n,r}\le2/r$.  On a dyadic block
$a_j\le r<2a_j$,
\[
 \sum_{a_j\le r<2a_j}a_{n,r}\Delta_{n,r}
 \le C\sup_{a_j\le r<2a_j}\Delta_{n,r}.
\]
Proposition~\ref{prop:unweighted} handles the sum over blocks.  By
Lemma~\ref{lem:exceptional}, the second contribution summed over $r$ is at
most
\[
 C_\kappa\left(\frac{U_n}{n}\right)^\beta
 \sum_{r\in\cI_n}a_{n,r}
 \le C_\kappa(\log n)^{1-A_0\beta}=o(1),
\]
because $A_0\beta>1$.  This proves \eqref{eq:Campbell}.
\end{proof}

\section{A dimension-free product-Poisson Stein lemma}

We record the exact configuration-space statement needed to turn
Proposition~\ref{prop:Campbell} into total variation. This is the
immigration--death Stein construction for Poisson processes
\cite[Chapter~10]{BarbourHolstJanson1992}; the first-difference bound needed
here is proved directly to keep its dimension independence explicit.

\begin{lemma}[Campbell-to-Poisson transfer]
\label{lem:Stein}
Let $I$ be finite, let $X=(X_i)_{i\in I}$ take values in $\Z_+^I$, and let
$\lambda_i\ge0$.  Suppose that for every family
$g_i:\Z_+^I\to[-1,1]$,
\begin{equation}\label{eq:abstract-Campbell}
 \left|
 \Ee\sum_{i\in I}X_i g_i(X-e_i)
 -\sum_{i\in I}\lambda_i\Ee g_i(X)
 \right|\le\varepsilon.
\end{equation}
Then
\begin{equation}\label{eq:Stein-TV}
 d_{\TV}\left(
 \cL(X),\bigotimes_{i\in I}\Pois(\lambda_i)
 \right)\le\varepsilon.
\end{equation}
The constant is independent of $|I|$ and of $\sum_i\lambda_i$.
\end{lemma}

\begin{proof}
Let $Z=(Z_i)_{i\in I}$ have the target product-Poisson law.  Consider the
immigration--death generator
\begin{align}
 \cA h(\eta)
 ={}&\sum_{i\in I}\lambda_i[h(\eta+e_i)-h(\eta)]
 \notag\\
 &+\sum_{i\in I}\eta_i[h(\eta-e_i)-h(\eta)].
 \label{eq:ID-generator}
\end{align}
For an indicator $f=\one_A$, let
\begin{equation}\label{eq:Stein-solution}
 h_f(\eta)=-\int_0^\infty
 \left(\Ee_\eta f(Y_t)-\Ee f(Z)\right)\dd t,
\end{equation}
where $(Y_t)$ is the immigration--death process with generator $\cA$.
Then
\[
 \cA h_f=f-\Ee f(Z).
\]
Couple processes started from $\eta$ and $\eta+e_i$ by using the same
immigrations and deaths.  Their only discrepancy is the extra initial
particle, which survives to time $t$ with probability $e^{-t}$.  Hence
\begin{equation}\label{eq:Stein-factor}
 \sup_{\eta,i}|h_f(\eta+e_i)-h_f(\eta)|
 \le\int_0^\infty e^{-t}\dd t=1.
\end{equation}
Put $g_i(\eta)=h_f(\eta+e_i)-h_f(\eta)$.  Then
\begin{align*}
 \Ee f(X)-\Ee f(Z)
 &=\Ee\cA h_f(X)\\
 &=\sum_i\lambda_i\Ee g_i(X)
 -\Ee\sum_iX_i g_i(X-e_i).
\end{align*}
Equation~\eqref{eq:abstract-Campbell} bounds the absolute value by
$\varepsilon$.  Take the supremum over events $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:TV-main}]
Apply Lemma~\ref{lem:Stein} to Proposition~\ref{prop:Campbell} with
$\lambda_r=a_{n,r}$.  This gives
\begin{equation}\label{eq:TV-anr}
 d_{\TV}\left(
 \cL(\xi_n),
 \bigotimes_{r\in\cI_n}\Pois(a_{n,r})
 \right)\le\varepsilon_n=o(1).
\end{equation}
For Poisson variables,
\[
 d_{\TV}(\Pois(\lambda),\Pois(\mu))
 \le |\lambda-\mu|.
\]
Therefore
\begin{align*}
 d_{\TV}\left(
 \bigotimes_{r\in\cI_n}\Pois(a_{n,r}),
 \bigotimes_{r\in\cI_n}\Pois(1/r)
 \right)
 &\le\sum_{r\in\cI_n}\frac1{n-r}\\
 &\le C\frac{U_n}{n}=o(1).
\end{align*}
The triangle inequality proves \eqref{eq:TV-main}.
\end{proof}

\begin{remark}[Why the theorem is genuinely high-dimensional]
The number of coordinates is of order $U_n$, and the total Poisson intensity
is of order $\log n$.  The conclusion is not obtained by checking any fixed
collection of cycle lengths.  The dimension-free Stein factor in
\eqref{eq:Stein-factor} is what permits the summation of the one-switch
errors over the entire growing window.
\end{remark}

\section{The logarithmic Poisson field}

We first prove the functional theorem for the independent Poisson reference
process.  Let $(Z_{n,r})_{r\in\cI_n}$ be independent with
\begin{equation}\label{eq:Poisson-anr}
 Z_{n,r}\sim\Pois(a_{n,r}),
\end{equation}
and put
\[
 \ell_n=\log n,
 \qquad
 u_{n,r}=\frac{\log r}{\ell_n}.
\]
Define the two-dimensional process
\begin{equation}\label{eq:Mn}
 M_n(t)=\frac1{\sqrt{\ell_n}}
 \sum_{\substack{r\in\cI_n\\u_{n,r}\le t}}
 (Z_{n,r}-a_{n,r})
 \begin{pmatrix}1\\ \sqrt3\,u_{n,r}\end{pmatrix},
 \qquad 0\le t\le1.
\end{equation}

\subsection{Uniform logarithmic Riemann sums}

\begin{lemma}[Uniform logarithmic moment sums]
\label{lem:Riemann}
For $k=0,1,2$,
\begin{equation}\label{eq:Riemann}
 \sup_{0\le t\le1}
 \left|
 \frac1{\ell_n^{k+1}}
 \sum_{\substack{r\in\cI_n\\r\le n^t}}
 a_{n,r}(\log r)^k
 -\frac{t^{k+1}}{k+1}
 \right|
 \longrightarrow0.
\end{equation}
\end{lemma}

\begin{proof}
Use
\[
 a_{n,r}=\frac1r+\frac1{n-r}.
\]
The $1/(n-r)$ contribution is bounded uniformly in $t$ by
\[
 \frac{C}{\ell_n^{k+1}}
 \frac{U_n}{n}(\log n)^k=o(1).
\]
For the $1/r$ contribution, integral comparison gives, uniformly for
$2\le x\le n$,
\[
 \sum_{r\le x}\frac{(\log r)^k}{r}
 =\frac{(\log x)^{k+1}}{k+1}+O_k(1+(\log x)^k/x).
\]
Restricting to $b_n<r\le U_n$ removes at most
\[
 O((\log b_n)^{k+1})+O(\ell_n^k\log(n/U_n))
 =O(\ell_n^k\log\ell_n).
\]
After division by $\ell_n^{k+1}$ this is $o(1)$, uniformly in $t$.
\end{proof}

The deterministic covariance matrix of $M_n(t)$ is
\begin{equation}\label{eq:Qn}
 Q_n(t)=\frac1{\ell_n}
 \sum_{\substack{r\in\cI_n\\u_{n,r}\le t}}
 a_{n,r}
 \begin{pmatrix}
 1&\sqrt3u_{n,r}\\
 \sqrt3u_{n,r}&3u_{n,r}^2
 \end{pmatrix}.
\end{equation}
By Lemma~\ref{lem:Riemann},
\begin{equation}\label{eq:Q-limit}
 \sup_{0\le t\le1}\|Q_n(t)-Q(t)\|\longrightarrow0,
 \qquad
 Q(t)=
 \begin{pmatrix}
 t&\frac{\sqrt3}{2}t^2\\[1mm]
 \frac{\sqrt3}{2}t^2&t^3
 \end{pmatrix}.
\end{equation}

\subsection{A triangular-array functional CLT}

\begin{proposition}[Poisson functional CLT]
\label{prop:Poisson-FCLT}
The processes $M_n$ converge in $D([0,1],\R^2)$ to
\begin{equation}\label{eq:Gaussian-limit-process}
 G(t)=\left(W(t),\sqrt3\int_0^t u\,\dd W(u)\right).
\end{equation}
\end{proposition}

\begin{proof}
Order the independent centered increments in \eqref{eq:Mn} by increasing
$r$.  Their covariance partial sums converge uniformly to $Q(t)$ by
\eqref{eq:Q-limit}.  It remains to verify the Lindeberg condition.

Let
\[
 v_{n,r}=\frac1{\sqrt{\ell_n}}
 \begin{pmatrix}1\\ \sqrt3u_{n,r}\end{pmatrix}.
\]
Then $\|v_{n,r}\|\le2/\sqrt{\ell_n}$.  If
$Z\sim\Pois(\lambda)$, then
\[
 \Ee(Z-\lambda)^4=\lambda+3\lambda^2.
\]
Consequently,
\begin{align*}
 \sum_{r\in\cI_n}
 \Ee\left\|v_{n,r}(Z_{n,r}-a_{n,r})\right\|^4
 &\le\frac{C}{\ell_n^2}
 \sum_{r\in\cI_n}(a_{n,r}+a_{n,r}^2)\\
 &=O(\ell_n^{-1}).
\end{align*}
For every $\varepsilon>0$, the Lindeberg sum is bounded by
$\varepsilon^{-2}$ times this fourth-moment sum and therefore tends to zero.
The standard martingale or independent-triangular-array functional CLT now
gives a continuous centered Gaussian martingale with covariance $Q$.
Since
\[
 Q(t)=\int_0^t
 \begin{pmatrix}1\\ \sqrt3u\end{pmatrix}
 \begin{pmatrix}1&\sqrt3u\end{pmatrix}\dd u,
\]
the limit has the representation \eqref{eq:Gaussian-limit-process}.
\end{proof}

\begin{remark}[Continuous-limit tightness]
The covariance partial-sum convergence and Lindeberg calculation in the
proof give tightness by the independent-increment functional CLT
\cite[Chapter~7]{EthierKurtz1986}; see also \cite[Chapter~3]{Billingsley1999}. The fourth-moment calculation also
makes the maximal jump vanish in probability. Together these give
$C$-tightness, not merely a maximum-jump bound. We state the result in the
standard $J_1$ topology on $D([0,1],\R^2)$.
\end{remark}

\section{Transfer to the Luce intermediate field}

Define
\begin{equation}\label{eq:intermediate-process}
 \widehat M_n(t)=\frac1{\sqrt{\ell_n}}
 \sum_{\substack{r\in\cI_n\\u_{n,r}\le t}}
 (C_{n,r}-a_{n,r})
 \begin{pmatrix}1\\ \sqrt3u_{n,r}\end{pmatrix}.
\end{equation}

\begin{proposition}[Intermediate Luce functional CLT]
\label{prop:Luce-intermediate-FCLT}
One has
\begin{equation}\label{eq:Luce-intermediate-FCLT}
 \widehat M_n\Rightarrow
 \left(W(t),\sqrt3\int_0^t u\,\dd W(u)\right)
\end{equation}
in $D([0,1],\R^2)$.
\end{proposition}

\begin{proof}
The map from the finite vector $(x_r)_{r\in\cI_n}$ to the path in
\eqref{eq:intermediate-process} is measurable.  Total variation cannot
increase under a measurable map. Equation~\eqref{eq:TV-anr}, with the
matching means $a_{n,r}$, therefore gives
\[
 d_{\TV}(\cL(\widehat M_n),\cL(M_n))\longrightarrow0.
\]
Apply Proposition~\ref{prop:Poisson-FCLT}.
\end{proof}

The same argument gives arbitrary finite families of bounded logarithmic
weights.

\begin{proposition}[Intermediate Gaussian field]
\label{prop:intermediate-field}
Let $f_1,\ldots,f_d$ be bounded Riemann-integrable functions on $[0,1]$.
Then
\begin{align}
 &\left(
 \frac1{\sqrt{\ell_n}}
 \sum_{r\in\cI_n}f_j(u_{n,r})(C_{n,r}-a_{n,r})
 \right)_{j=1}^d
 \notag\\
 &\hspace{2cm}\Rightarrow
 N(0,\Sigma),
 \qquad
 \Sigma_{ij}=\int_0^1f_i(u)f_j(u)\,\dd u.
 \label{eq:intermediate-field}
\end{align}
\end{proposition}

\begin{proof}
Transfer to the product-Poisson field by total variation.  For any fixed
linear combination $f=\sum_jt_jf_j$, the centered Poisson sum has variance
\[
 \frac1{\ell_n}\sum_{r\in\cI_n}a_{n,r}f(u_{n,r})^2
 \longrightarrow\int_0^1f(u)^2\dd u.
\]
For completeness, the measures
\[
 \frac1{\ell_n}\sum_{r\in\cI_n}a_{n,r}\delta_{u_{n,r}}
\]
converge weakly to Lebesgue measure on $[0,1]$ by the uniform interval
sums in Lemma~\ref{lem:Riemann}. A bounded Riemann-integrable $f$ has a
Lebesgue-null discontinuity set, as does $f^2$, so this weak convergence
justifies the displayed variance limit. The maximal coefficient is
$O(\ell_n^{-1/2})$, and the same fourth-moment argument as above gives
Lindeberg. Degenerate limiting variance gives convergence to zero by
Chebyshev's inequality. Apply Cram\'er--Wold.
\end{proof}

\section{Restoring the full cycle processes}

Define the intermediate count and additive processes
\begin{align}
 K_n^\circ(t)&=\sum_{\substack{r\in\cI_n\\r\le n^t}}C_{n,r},
 \label{eq:Kcirc}\\
 B_n^\circ(t)&=\sum_{\substack{r\in\cI_n\\r\le n^t}}(\log r)C_{n,r}.
 \label{eq:Bcirc-process}
\end{align}
Because all omitted summands are nonnegative,
\begin{align}
 \sup_{0\le t\le1}|K_n(t)-K_n^\circ(t)|
 &\le\sum_{r\le b_n}C_{n,r}+\sum_{r>U_n}C_{n,r},
 \label{eq:K-uniform-omit}\\
 \sup_{0\le t\le1}|B_n(t)-B_n^\circ(t)|
 &\le\sum_{r\le b_n}(\log r)C_{n,r}
 +\sum_{r>U_n}(\log r)C_{n,r}.
 \label{eq:B-uniform-omit}
\end{align}

\begin{lemma}[Uniform restoration of omitted cycle lengths]
\label{lem:restore}
One has
\begin{align}
 \sup_{0\le t\le1}
 \frac{|K_n(t)-K_n^\circ(t)|}{\sqrt{\ell_n}}
 &\longrightarrow0
 &&\text{in }L^1,
 \label{eq:restore-K}\\
 \sup_{0\le t\le1}
 \frac{|B_n(t)-B_n^\circ(t)|}{\ell_n^{3/2}}
 &\longrightarrow0
 &&\text{in }L^1.
 \label{eq:restore-B}
\end{align}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:crude}, the expectation of the right side in
\eqref{eq:K-uniform-omit} is
\[
 O_\kappa(\log b_n+1+\log(n/U_n))
 =O_\kappa(\log\ell_n)=o(\sqrt{\ell_n}).
\]
The expectation of the right side in \eqref{eq:B-uniform-omit} is
\[
 O_\kappa((\log b_n)^2+\ell_n\{1+\log(n/U_n)\})
 =O_\kappa(\ell_n\log\ell_n)
 =o(\ell_n^{3/2}).
\]
\end{proof}

We next replace the exact intermediate Poisson centers by the classical
centers.

\begin{lemma}[Uniform deterministic centering]
\label{lem:centering}
Uniformly for $0\le t\le1$,
\begin{align}
 \sum_{\substack{r\in\cI_n\\r\le n^t}}a_{n,r}
 &=t\ell_n+O(\log\ell_n),
 \label{eq:center-K}\\
 \sum_{\substack{r\in\cI_n\\r\le n^t}}a_{n,r}\log r
 &=\frac12t^2\ell_n^2+O(\ell_n\log\ell_n).
 \label{eq:center-B}
\end{align}
\end{lemma}

\begin{proof}
This is Lemma~\ref{lem:Riemann} for $k=0,1$, with the error from deleting the
lower and upper ranges retained rather than divided by the leading scale.
The $1/(n-r)$ portion contributes $O(U_n/n)$ in \eqref{eq:center-K} and
$O(\ell_nU_n/n)$ in \eqref{eq:center-B}.
\end{proof}

\begin{theorem}[Bivariate additive functional theorem]
\label{thm:additive-functional}
In $D([0,1],\R^2)$,
\begin{equation}\label{eq:additive-functional}
 \boxed{
 \left(
 \frac{K_n(t)-t\ell_n}{\sqrt{\ell_n}},
 \frac{B_n(t)-\frac12t^2\ell_n^2}{\sqrt{\ell_n^3/3}}
 \right)_{0\le t\le1}
 \Rightarrow
 \left(
 W(t),\sqrt3\int_0^t u\,\dd W(u)
 \right)_{0\le t\le1}.}
\end{equation}
\end{theorem}

\begin{proof}
The two coordinates of \eqref{eq:intermediate-process} are
\[
 \frac{K_n^\circ(t)-\sum_{r\in\cI_n,r\le n^t}a_{n,r}}
      {\sqrt{\ell_n}}
\]
and
\[
 \frac{B_n^\circ(t)-\sum_{r\in\cI_n,r\le n^t}a_{n,r}\log r}
      {\sqrt{\ell_n^3/3}}.
\]
Apply Proposition~\ref{prop:Luce-intermediate-FCLT}, then use
Lemmas~\ref{lem:restore} and \ref{lem:centering} and Slutsky's theorem in
$D([0,1],\R^2)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:total-cycle-clt}]
Take $t=1$ in Theorem~\ref{thm:additive-functional} for the first CLT.
For the expectation, the exact mean switching identity gives
\[
 \sum_{r\in\cI_n}|\Ee C_{n,r}-a_{n,r}|
 \le\sum_{r\in\cI_n}a_{n,r}\Delta_{n,r}=o(1)
\]
by Proposition~\ref{prop:unweighted} and harmonic summation within blocks.
The omitted counts have expected total
\[
 O_\kappa\{\log b_n+1+\log(n/U_n)\}=O_\kappa(\log\ell_n)
\]
by Lemma~\ref{lem:crude}; at most one cycle exceeds $n/2$.
Lemma~\ref{lem:centering} now gives
$\Ee K_n=\ell_n+O_\kappa(\log\ell_n)$.
Since $\log\ell_n=o(\sqrt{\ell_n})$, replacing $\ell_n$ by
$\Ee K_n$ in the center preserves the CLT.
This argument also yields the same expectation error uniformly in $t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:isonormal}]
Apply Proposition~\ref{prop:intermediate-field}.  Replacing $a_{n,r}$ by
$1/r$ changes each normalized deterministic center by
\[
 O\left(\frac1{\sqrt{\ell_n}}\sum_{r\le U_n}\frac1{n-r}\right)=o(1).
\]
For a bounded $f$, the omitted random contribution is bounded by
$\|f\|_\infty$ times the omitted cycle count in
\eqref{eq:K-uniform-omit}, which is $o_{L^1}(\sqrt{\ell_n})$.  The omitted
$1/r$ center has size $O(\log\ell_n)$.  Cram\'er--Wold completes the proof.
\end{proof}

\section{Functional additive-to-LCM transfer}

For $m\ge1$, define the cumulative divisibility count
\begin{equation}\label{eq:Dmt}
 D_{n,m}(t)=\sum_{\substack{r\le n^t\\m\mid r}}C_{n,r}.
\end{equation}
Let $\Lambda$ be the von Mangoldt function.  The identities
\[
 \log r=\sum_{m\mid r}\Lambda(m)
\]
and
\[
 \cO_n(t)=\sum_{m\le n^t}\Lambda(m)
 \one_{\{D_{n,m}(t)\ge1\}}
\]
give the exact process decomposition
\begin{equation}\label{eq:process-vonmangoldt}
 B_n(t)-\cO_n(t)
 =\sum_{m\le n^t}\Lambda(m)(D_{n,m}(t)-1)_+.
\end{equation}

\begin{lemma}[Monotonicity of the product--LCM discrepancy]
\label{lem:monotone-discrepancy}
The process
\[
 t\longmapsto B_n(t)-\cO_n(t)
\]
is nonnegative and nondecreasing.  Consequently,
\begin{equation}\label{eq:sup-discrepancy}
 \sup_{0\le t\le1}|B_n(t)-\cO_n(t)|
 =B_n(1)-\log\ord(\sigma_n).
\end{equation}
\end{lemma}

\begin{proof}
For every $m$, $D_{n,m}(t)$ is nondecreasing in $t$, and
$x\mapsto(x-1)_+$ is nondecreasing.  Apply
\eqref{eq:process-vonmangoldt}.
\end{proof}

\begin{proposition}[Uniform functional LCM transfer]
\label{prop:functional-LCM-transfer}
One has
\begin{equation}\label{eq:functional-LCM-transfer}
 \sup_{0\le t\le1}
 \frac{|B_n(t)-\cO_n(t)|}{\ell_n^{3/2}}
 \longrightarrow0
\end{equation}
in $L^1$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:monotone-discrepancy} and
Input Theorem~\ref{input:arithmetic},
\[
 \Ee\sup_{0\le t\le1}|B_n(t)-\cO_n(t)|
 =\Ee[B_n-\log O_n]
 \le C_\kappa\ell_n\log\ell_n
 =o(\ell_n^{3/2}).
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-functional}]
After a common rescaling, the rate hypothesis is exactly
\eqref{eq:comparable}.  Theorem~\ref{thm:additive-functional} gives the
bivariate count/additive-process limit.  Proposition
\ref{prop:functional-LCM-transfer} replaces $B_n(t)$ by $\cO_n(t)$ uniformly
in $t$ at the second-coordinate scale.  Slutsky's theorem proves
\eqref{eq:main-functional}.
\end{proof}

\section{Multivariate consequences}

The process theorem immediately gives all fixed finite-time joint laws.

\begin{corollary}[Uniform exact-mean centering]
\label{cor:functional-exact-mean}
For every fixed comparability bound $\kappa$, uniformly over its rate arrays,
\begin{align*}
 \sup_{0\le t\le1}|\Ee K_n(t)-t\ell_n|
 &=O_\kappa(\log\ell_n),\\
 \sup_{0\le t\le1}|\Ee\cO_n(t)-\tfrac12t^2\ell_n^2|
 &=O_\kappa(\ell_n\log\ell_n).
\end{align*}
Consequently Theorem~\ref{thm:main-functional} remains valid when each
coordinate is centered by its pointwise exact expectation.
\end{corollary}

\begin{proof}
The mean-switch argument in the proof of
Corollary~\ref{cor:total-cycle-clt} gives
$\sum_{r\in\cI_n}|\Ee C_{n,r}-a_{n,r}|=o(1)$.
Every partial sum is bounded by this absolute sum; inserting $\log r$
costs at most $\ell_n$. Combine these bounds with the expectation
estimates in Lemma~\ref{lem:restore} and the uniform deterministic centers
in Lemma~\ref{lem:centering}. This proves the assertions for $K_n$ and
$B_n$. Finally,
\[
 0\le\Ee[B_n(t)-\cO_n(t)]
 \le\Ee[B_n(1)-\cO_n(1)]
 =O_\kappa(\ell_n\log\ell_n)
\]
by the monotone discrepancy and the scalar arithmetic input. Dividing by
the respective fluctuation scales makes both uniform centering errors
vanish, so Slutsky's theorem applies. No moment transfer from total
variation is used.
\end{proof}

\begin{corollary}[Independent random rate environments]
\label{cor:functional-random-environment}
Let $\theta_n=(\theta_{n,1},\ldots,\theta_{n,n})$ be a random positive
rate vector, independent of iid unit exponential variables $E_{n,i}$,
and set $X_{n,i}=E_{n,i}/\theta_{n,i}$. Suppose that
\[
 \kappa_n=\frac{\max_i\theta_{n,i}}{\min_i\theta_{n,i}}
\]
is tight. Let $V_n$ be the deterministically centered bivariate process
on the left side of \eqref{eq:main-functional}, and let $G$ have the law
on its right side. For any bounded metric generating the $J_1$ topology,
with corresponding bounded-Lipschitz distance $d_{\rm BL}$,
\[
 d_{\rm BL}\bigl(\cL(V_n\mid\theta_n),\cL(G)\bigr)
 \longrightarrow0\quad\text{in probability}.
\]
In particular, $V_n\Rightarrow G$ unconditionally. The same conditional
and unconditional distributional limits hold after centering by the
pointwise conditional expectations given $\theta_n$.
\end{corollary}

\begin{proof}
For each fixed $K$, Theorem~\ref{thm:main-functional} gives convergence
uniformly over deterministic arrays with ratio at most $K$.
Equivalently, a failure of this uniform statement would select a
deterministic triangular array contradicting that theorem. On
$\{\kappa_n\le K\}$ the conditional distance is thus bounded by a
deterministic quantity tending to zero. Tightness removes the complement
by first letting $n\to\infty$ and then $K\to\infty$. The distance is
bounded, so its expectation tends to zero, yielding unconditional
convergence. Corollary~\ref{cor:functional-exact-mean} supplies the
conditional-centering version by the same truncation in $K$.
Tightness of $\kappa_n$ alone implies no unconditional moment asymptotics.
\end{proof}

\begin{corollary}[Empirical logarithmic cycle-length bridge]
\label{cor:empirical-bridge}
Let $F_n(t)=K_n(t)/K_n(1)$, the empirical distribution function of
logarithmic cycle lengths, counting each cycle once. Under the fixed-ratio
hypothesis,
\[
 \left(\sqrt{\ell_n}(F_n(t)-t)_{0\le t\le1},
       \frac{K_n(1)-\ell_n}{\sqrt{\ell_n}}\right)
 \Rightarrow\bigl((W(t)-tW(1))_{0\le t\le1},W(1)\bigr)
\]
in $D([0,1],\R)\times\R$. The limiting Brownian bridge and endpoint
normal are independent. This extends the uniform-permutation bridge
corollary of DeLaurentis--Pittel~\cite{DeLaurentisPittel1985}.
\end{corollary}

\begin{proof}
Put $A_n(t)=(K_n(t)-t\ell_n)/\sqrt{\ell_n}$. Then
\[
 \sqrt{\ell_n}(F_n(t)-t)
 =\frac{\ell_n}{K_n(1)}\{A_n(t)-tA_n(1)\}.
\]
The count-process limit gives $K_n(1)/\ell_n\to1$ in probability and
joint convergence of the displayed process and $A_n(1)$. Continuous
mapping at continuous paths proves the claim. The cross covariance
$\Cov(W(t)-tW(1),W(1))$ vanishes for every $t$; joint Gaussianity yields
independence.
\end{proof}

\begin{corollary}[Finite-time multivariate law]
\label{cor:finite-time}
Fix $0\le t_1<\cdots<t_d\le1$.  The $2d$-vector consisting of
\[
 \frac{K_n(t_j)-t_j\ell_n}{\sqrt{\ell_n}}
 \quad\text{and}\quad
 \frac{\cO_n(t_j)-\frac12t_j^2\ell_n^2}
      {\sqrt{\ell_n^3/3}},
 \qquad 1\le j\le d,
\]
converges to a centered Gaussian vector whose covariance is determined by
\eqref{eq:cov-count-count}--\eqref{eq:cov-order-order}.
\end{corollary}

\begin{proof}
Apply the continuous evaluation map at the fixed times to
Theorem~\ref{thm:main-functional}; the limit paths are continuous.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:endpoint-joint}]
Take $t=1$ in Theorem~\ref{thm:main-functional}.  Equations
\eqref{eq:cov-count-count}--\eqref{eq:cov-order-order} give the displayed
covariance matrix.
\end{proof}

\begin{corollary}[Independent logarithmic annuli]
\label{cor:annuli}
Fix disjoint intervals $(s_j,t_j]\subset[0,1]$.  The corresponding normalized
increment vectors
\[
 \left(
 \frac{K_n(t_j)-K_n(s_j)-(t_j-s_j)\ell_n}{\sqrt{\ell_n}},
 \frac{\cO_n(t_j)-\cO_n(s_j)-\frac12(t_j^2-s_j^2)\ell_n^2}
      {\sqrt{\ell_n^3/3}}
 \right)
\]
converge jointly to independent centered Gaussian vectors.  For one annulus
$(s,t]$, the covariance matrix is
\[
 \begin{pmatrix}
 t-s&\frac{\sqrt3}{2}(t^2-s^2)\\[1mm]
 \frac{\sqrt3}{2}(t^2-s^2)&t^3-s^3
 \end{pmatrix}.
\]
\end{corollary}

\begin{proof}
The limiting increments are stochastic integrals against $W$ over disjoint
intervals and are therefore independent.
\end{proof}

\begin{corollary}[Time-changed Brownian order process]
\label{cor:time-change}
The second coordinate of Theorem~\ref{thm:main-functional} may be written as
\[
 \left(B(t^3)\right)_{0\le t\le1}
\]
in distribution, where $B$ is standard Brownian motion.
\end{corollary}

\begin{proof}
The process $\sqrt3\int_0^tu\,\dd W(u)$ is a centered continuous Gaussian
martingale with quadratic variation
\[
 3\int_0^t u^2\dd u=t^3.
\]
Apply the Dambis--Dubins--Schwarz representation, or compare Gaussian
covariances directly.
\end{proof}

At the endpoint, the common-noise representation gives a useful regression
identity.

\begin{corollary}[Endpoint Gaussian regression]
\label{cor:regression}
Let $(Z_K,Z_O)$ denote the limiting endpoint pair.  Then
\[
 Z_O\stackrel d=\frac{\sqrt3}{2}Z_K+\frac12Z_\perp,
\]
where $Z_K,Z_\perp$ are independent standard normals.  Thus the normalized
cycle count explains three quarters of the limiting order variance.
\end{corollary}

\section{Relation to quantitative results and remaining questions}

The present proof chooses square-root terminal depth. Its unweighted
Campbell error tends to zero, but the reset contribution of order
$\exp\{-c_\kappa\sqrt{\log\log n}\}$ is not a sharp scalar rate.
The free-depth theorem also admits linear logarithmic depth; the
quantitative supplement~\cite{LongBerry2026} uses that choice to obtain
polynomial passive-mark Poisson approximation. These are different
specializations of the same endpoint construction, not conflicting claims
about its strength.

The separate total-cycle manuscript~\cite{LongCount2026} keeps both omitted
cycle ranges as a passive count, uses mean-matched Poisson smoothing, and
proves the sharp exact-mean Berry--Esseen theorem and lattice Edgeworth
expansions. Its count-only argument does not import the nonlinear arithmetic
analysis for logarithmic order. The scalar order manuscript remains a
separate proof and an explicit source for the arithmetic interface used here.

The count CLT alone does not supply the profile-dependent constant in
$\Ee K_n=\log n+\kappa_f+o(1)$ or higher cumulant corrections.
The separate analytic theorem~\cite{LongMod2026} identifies the mean
constant and fixed higher factorial-cumulant limits for positive continuous
profiles, and gives bounded mean and variance-minus-mean corrections for
arbitrary comparable arrays. These conclusions are not proof inputs here.
A quantitative process theorem additionally
requires an explicitly selected path metric; an endpoint Kolmogorov rate
is not a path-space error bound. Covariances displayed in this paper are
those of the Gaussian limit, not finite-$n$ covariance asymptotics inferred
without uniform integrability.

\section{Integration audit record}

The companion repository audit records the following checked interfaces:
right-composition and split orientation in the marked clock identity;
truncation-uniform one-/two-root errors; direct unweighted dyadic summation;
the factor two in the exceptional-source bound; the dimension-free Stein
factor; and uniform cutoff restoration. The explicit total-count corollary
above records the separate first-moment argument. The general weighted
field records the harmonic-measure justification for Riemann-integrable
weights. The abstract appendix below specifies its time domain and path
regularity. No historical rejected proof is used by this chain.

The repository preserves the original working source and its scoped audit,
so the changes and their provenance can be checked independently. Successful
compilation or finite identity tests are not substitutes for mathematical
review or formalization.

\appendix

\section{A general weighted additive-to-LCM process transfer}

The monotonicity argument is independent of permutations and may be useful in
other component models.

Let $(C_{n,r})_{r\ge1}$ be arbitrary nonnegative integer-valued variables and
let $x_n(t)$ be a finite, nondecreasing integer-valued cutoff on
$0\le t\le1$, chosen so that the displayed processes are c\`adl\`ag.
Assume also that any centered processes in the convergence statement are
random elements of $D([0,1],\R)$. Define
\[
 A_n(t)=\sum_{r\le x_n(t)}C_{n,r}\log r,
\]
and
\[
 L_n(t)=\log\lcm\{r\le x_n(t):C_{n,r}>0\}.
\]

\begin{proposition}[Abstract functional additive-to-LCM transfer]
\label{prop:abstract-transfer}
The discrepancy $A_n(t)-L_n(t)$ is nonnegative and nondecreasing.  Hence, for
any deterministic scale $s_n>0$,
\[
 \sup_{0\le t\le1}\frac{|A_n(t)-L_n(t)|}{s_n}
 =\frac{A_n(1)-L_n(1)}{s_n}.
\]
Consequently, if
\[
 \frac{A_n(\cdot)-a_n(\cdot)}{s_n}\Rightarrow X(\cdot)
\]
in $D$ and
\[
 \frac{A_n(1)-L_n(1)}{s_n}\longrightarrow0
\]
in probability, then
\[
 \frac{L_n(\cdot)-a_n(\cdot)}{s_n}\Rightarrow X(\cdot).
\]
\end{proposition}

\begin{proof}
Put
\[
 D_{n,m}(t)=\sum_{\substack{r\le x_n(t)\\m\mid r}}C_{n,r}.
\]
Then
\[
 A_n(t)-L_n(t)
 =\sum_m\Lambda(m)(D_{n,m}(t)-1)_+.
\]
Each summand is nonnegative and nondecreasing in $t$.  The functional transfer
is Slutsky's theorem under the uniform perturbation displayed above.
\end{proof}

\section{A finite-dimensional covariance formula}

For later quantitative work, it is useful to record the covariance of all
linear combinations of the two limiting processes.  Let
\[
 X(t)=W(t),
 \qquad
 Y(t)=\sqrt3\int_0^t u\,\dd W(u).
\]
For coefficients $a_j,b_j$ and times $t_j$,
\[
 \sum_j\{a_jX(t_j)+b_jY(t_j)\}
 =\int_0^1
 \left[
 \sum_j\{a_j+\sqrt3b_ju\}\one_{\{u\le t_j\}}
 \right]\dd W(u).
\]
Therefore its variance is
\begin{equation}\label{eq:general-variance}
 \int_0^1
 \left[
 \sum_j\{a_j+\sqrt3b_ju\}\one_{\{u\le t_j\}}
 \right]^2\dd u.
\end{equation}
This is the covariance form that should be preserved in any multivariate
Berry--Esseen or Edgeworth extension.

\end{document}